\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[left=1in,right=1in,top=0.99in,bottom=0.96in,headheight=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}
\definecolor{ink}{RGB}{16,64,91}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,pdfauthor={Robert Barritz},pdftitle={A sharp triangle correction for spanning-tree counts in regular graphs}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ind}{\mathbf 1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\PaperTitle{A sharp triangle correction for spanning-tree counts in regular graphs}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{24 December 2026}
\begin{document}
\thispagestyle{plain}
\PaperTitleBlock
\begin{abstract}
We give a sharp uniform inequality for spanning-tree counts in connected simple \(d\)-regular graphs for \(d\ge10^6\). After a correction linear in the number of triangles, the optimal exponential base is the one obtained by deleting an edge from \(K_{d,d}\). This also determines the infimum for triangle-free and for bipartite graphs. At fixed degree the finite-order problem reduces, in each residue class modulo \(2d\), to a finite list of expressions valid simultaneously for an unbounded interval of triangle penalties. With bridges forbidden, rings of the deleted-edge blocks are the unique minimizers at all sufficiently large multiples of \(2d\).
\end{abstract}
\PaperFullLeanAssuranceStatus{The sharp inequality, both infima and all finite-order conclusions, including exact ring uniqueness, have been checked by Lean under the stated assumptions. The complete proof source was rebuilt under resource guards and the resulting declaration and axiom reports were checked. The accompanying support explains the evidence and proof-route correspondences. An independent AI review of Revision 2 checked the arguments and reported a successful Linux replay. This version incorporates the resulting clarifications. No qualified human mathematical examination has been documented.}

\section{Tree counts and triangles}

Throughout, \(G\) is a finite connected simple undirected \(d\)-regular graph with \(d\ge10^6\). Write \(n=|V(G)|\), let \(\tau\) count spanning trees as edge sets and let \(H\) count unordered triangles. Put
\[
 L=\log d,\quad \rho=\frac{6H(G)}{nd^2},\quad
 D=d\left(L-\frac{\log\tau(G)}n\right),\quad
 \lambda=-\log(1-1/d),
\]
using natural logarithms. For a graph \(X\) of order \(s\), with \(d\) still the ambient degree, use
\[
 P=K_{d,d}-e,\qquad b=\big(d^{2d-4}(d-1)^2\big)^{1/(2d)},
 \qquad W_X=\frac{6H(X)}{d^3},\qquad
 Z_\sigma(X)=\frac{\tau(X)}{b^s}\exp(\sigma W_X).
\]
A large \(D\) means a small tree count. We ask how much of that deficit can be accounted for by triangles.

\begin{theorem}\label{th:sharp}
At each such \(d\),
\[
 \sup_G \big\{D-(1+\rho)L+\rho\big\}=\lambda .
\]
No finite graph attains the supremum. Equivalently \(Z_{L-1}(G)>1\) with sharp exponential base \(b\). The infimum of \(\tau(G)^{1/n}\) in the triangle-free class and in the bipartite class is \(b\).
\end{theorem}

The equivalence uses \(d(L-\log b)=L+\lambda\) and \(W_G=n\rho/d\). Alon \cite[pp.~176--178]{Alon} cycles copies of a connected regular graph with one edge deleted and illustrates the construction with a complete graph. Here we use \(K_{d,d}\) as the starting graph. The matrix-tree theorem gives \(d^{2d-2}\) trees in \(K_{d,d}\), and a fixed edge is used in a proportion \((2d-1)/d^2\) by symmetry. Hence \(\tau(P)=b^{2d}\). Join \(h\ge2\) copies cyclically by single links using both deficient vertices, called ports, once per copy. Consistently orient the two color classes so each link joins opposite colors. A tree omits one link or uses a separating two-forest in exactly one block. Restoring the deleted edge counts the latter forests. Therefore, for any \(\sigma\),
\begin{equation}\label{eq:ring}
 Z_\sigma(\text{ring of }h\text{ blocks})=h\gamma,
 \qquad \gamma=(1-1/d)^{-2}.
\end{equation}
Taking \(h\to\infty\) proves all sharpness assertions once the strict inequality is shown.

\begin{theorem}\label{th:order}
Fix \(d\) and a residue modulo \(2d\) containing arbitrarily large orders with \(nd\) even. Consider separately the unrestricted minimum of \(Z_\sigma(G)\) and its minimum over bridgeless graphs. For all sufficiently large \(n\) in the residue, each minimum has the form
\begin{equation}\label{eq:list}
 \min_{i\in I}\exp(\sigma w_i)(a_i n+c_i),\qquad w_i\ge0 ,
\end{equation}
with a finite list for each class and a starting order valid simultaneously for all real \(\sigma\ge L-1\).
With bridges forbidden, or for even degree, all \(a_i>0\). For the unrestricted minimum in odd degree one can take \(a_i=0\), \(c_i>0\), and every minimizer has a bridge. In either problem, above a finite penalty depending only on \(d\), every minimizer is triangle-free for all sufficiently large admissible orders.

For triangle-free graphs the normalized minimum \(\tau/b^n\) is eventually affine with positive slope when bridges are forbidden or the degree is even, and eventually constant in unrestricted odd degree. The bipartite minimum is eventually affine with positive slope in every even residue. With bridges forbidden, at all sufficiently large multiples of \(2d\) the unique minimizer up to isomorphism is the ring in \eqref{eq:ring}, with value \(n\gamma/(2d)\), simultaneously for every indicated penalty. The same ring is the unique tree-count minimizer in the bridgeless triangle-free and bipartite classes.
\end{theorem}

\paragraph{Context and method.}
Constantine, Ganesh and Magda \cite[Corollary~3.3]{CGM} bound tree counts from below using triangles under a complementary Laplacian trace condition. That condition, \(\operatorname{tr}(L_{\bar G}^3)<n^3\), fails for \(K_{d,d}\) here, since convexity gives a lower bound of \(n(n-1-d)^3\). For the limiting minimum of \(\tau(G)^{1/n}\) without a triangle penalty, Kostochka \cite{Kos} proved \(2^{3/4}\) at degree three and Sereni and Yilma \cite{SY} proved \(75^{1/5}\) at degree four. Gong and collaborators \cite{Gong} study a different bipartite minimum at fixed cycle rank. The companion paper \cite{Comp} treats the unrestricted tree count without a triangle penalty. We give the sparse-cut and clipping arguments below. The related published work \cite{A1} studies the two lowest triangle-free tree counts at orders close to multiples of \(2d\) and supplies the general clipping lemma used below. The pointwise density and finite-penalty results in \cite{S1} supply the triangle-free seed constructions used in the formal proof of Theorem~\ref{th:order}.  
\par
We split the graph across small cuts. Trees of the quotient pay for the boundary terms, and each remaining piece contributes a local gap. Among nonsingletons only \(P\) has gap zero. The main difficulty is the eigenvalue near \(-1\). It can use nearly all the spare determinant bound. We show that either the piece is bipartite or its triangles more than pay the remaining cost. The positive gaps bound the size of the core left after shortening strings of \(P\). Re-expanding these finitely many cores gives the list in \eqref{eq:list}.

\section{The local comparison}
Let \(a=L+\lambda,\ \sigma_0=L-1,\ u=(L-a/d)/(d-2)\), \(z=7d/16\), \(\eta=\log z/(z-1)\). Then \(L\le du\le L+0.01\) and \(\eta>2u\).
Below we use \(L>13.8,\ L/d<0.000014,\ e^4<55,\ \log(16/7)<0.827,\ \log2>0.69,\ 1/e<0.37\).
These follow from \(e^{2.3}<10<e^{7/3}\), the decrease of \((\log d)/d\), and the exponential series through degree 40 with tail at most \(x^{41}/(41!(1-x/42))\) for \(0\le x\le4\).

In each connected piece, split along a minimum cut if its size is below \(z\). Both shores are connected, since each component of a disconnected shore would have a positive boundary smaller than the cut. Repeat until no such cut remains. For a terminal piece \(X\) put \(s=|V(X)|,\ \beta=s/d,\ C_X=sL-\log\tau(X),\ k=ds-2|E(X)|\) and define
\[
 g_X=a\beta+\sigma_0 W_X-C_X+u(k-2)\ind_{\{k>0\}} .
\]
A singleton has gap zero. Contract the pieces to a connected loopless multigraph \(Q\), keeping parallel edges distinct. Set \(q=|E(Q)|-|V(Q)|+1\). Every induced subgraph on at least two vertices has a cut of size at most \(z\) by the first separating split. We use the following argument from \cite[Lemma~4]{Comp} to show \(\log\tau(Q)\ge\eta q\).
 
For one vertex this is immediate. Otherwise take a minimum cut of size \(c_0\le z\). Both shores are connected as above and inherit the induced-subgraph condition. With their cycle ranks \(q_1,q_2\) we have \(q=q_1+q_2+c_0-1\). A tree on each shore and one of the \(c_0\) crossing edges give distinct trees, counting parallel edges separately. Since \(\log t/(t-1)\) decreases for \(t>1\), we have \(\log c_0\ge\eta(c_0-1)\), also at \(c_0=1\). Induction gives the bound.
 
When there is more than one piece, lifting trees, using \(W_G\ge\sum_X W_X\) and \(\sum_X(k-2)=2q-2\), gives
\begin{equation}\label{eq:lift}
 \log Z_\sigma(G)\ge \sum_X g_X+\log\tau(Q)-2u(q-1)
 \ge\sum_X g_X+2u+(\eta-2u)q
 \qquad(\sigma\ge\sigma_0).
\end{equation}
With one piece, \(\log Z_{\sigma_0}(G)=g_G\).

\begin{lemma}\label{lem:local}
Every terminal nonsingleton has \(g_X>0\) except \(P\), which has \(g_P=0\). At fixed \(d\) the positive gaps are bounded below by \(\epsilon_d s\) for some \(\epsilon_d>0\).
\end{lemma}

We prove the lemma in this section and the next. Let \(a_v\) be the internal degrees, \(M=\operatorname{diag}(a_v)\), \(V=\sum a_v\), \(S=M^{-1/2}A_X M^{-1/2}\), and \(1=x_1>x_2\ge\cdots\ge x_s\ge-1\) its eigenvalues. Here \(A_X\) is the adjacency matrix. Since \(z\le a_v\le d\), the ordered-edge sum and ordered-triangle sum give
\begin{equation}\label{eq:tr}
 \beta\le T=\operatorname{tr}S^2\le\beta+\frac{16k}{7d^2},\quad T\le s/z,\quad
 W_X\le U=\operatorname{tr}S^3\le W_X+3(16/7)^2 k/d^2 .
\end{equation}
For \(T\) replace the second reciprocal degree by \(1/d\), with error at most \(\sum_v(a_v/z)(1/a_v-1/d)\). For \(U\) telescope the three reciprocal factors. At each position \(v\) appears at most \(a_vd\) times and the other two factors are at most \(1/z\) each.

Put \(f(x)=-\log(1-x)-x\), \(p(x)=Lx^2+(L-1)x^3-f(x)\) and \(R=\sum_{i\ge2}p(x_i)-\log\beta\). Summing normalized Laplacian cofactors as in \cite[Section~4]{Comp} and using \(\sum_{i\ge2}x_i=-1\) gives
\begin{align}
 C_X&=\sum_v\log(d/a_v)+\log V-1+\sum_{i\ge2}f(x_i)\notag\\
 &\le L\beta+(L-1)W_X+1.5k/d-R .\label{eq:det}
\end{align}
Indeed \(V\le\beta d^2\), and the omitted polynomial at \(1\) is \(2L-1\). By the chord bound for \(-\log\) on \([7/16,1]\) and \eqref{eq:tr}, the coefficient of \(k/d\) is at most
\((16/9)\log(16/7)+[16/7+3(16/7)^2]L/d<1.5\).
Thus
\begin{equation}\label{eq:local}
 g_X\ge R+\lambda\beta+(u-1.5/d)k-2u\ind_{\{k>0\}}.
\end{equation}

\subsection{Two spectral endpoints}
On \([-1,-3/4]\), \(p(-1)=\log2\) and
\(p'(x)\ge(L/3-3)x^2\ge0.06L\), since \(2x+3x^2\ge x^2/3\) and \(f'(x)\le0\). On the rest of the interval up to \(1\),
\begin{equation}\label{eq:p}
 p(x)\ge2x^2-\left[\log\frac{e^4}{d^2(1-x)}\right]_+ .
\end{equation}
Indeed \(f(x)/x^2=\int_0^1 t/(1-tx)\,dt\) is convex and at most one up to \(1/2\). Hence \(p(x)/x^2\) is concave, with the quotient extended at zero. At \(-3/4\) it exceeds two. At \(c=1-e^4/d^2\) and beyond, use
\[
 p(x)=\log(d^2(1-x))-(2-x^2-x^3)L+x-x^3
 \ge\log(d^2(1-x))-5Le^4/d^2 .
\]
This proves \eqref{eq:p} including the right endpoint of the concavity comparison.

For \(x_j>c\), \(j\ge2\), put \(i=j-1\) and \(\ell=\lceil z/2\rceil\). We use the clipping lemma of \cite[Appendix~A, inequality (H)]{A1} with its parameter \(m_*=d\), so its cut floor is exactly \(z=7d/16\). For clarity, if \(v\) is a Euclidean unit vector with degree-weighted mean zero and \(Y=v_w^2\) for any vertex \(w\), the lemma gives
\[
 zY^2\le4\,F(v)(2Y+4/\ell)
       \le4\,F(v)(2Y+8/z),
 \qquad F(v)=\sum_{ab\in E(X)}(v_a-v_b)^2.
\]

\paragraph{Proof of the clipping bound.}
First let \(g\) take values in \([0,M_0]\) with both endpoints attained, \(M_0>0\), and \(r_0<z/2\) interior vertices. Put \(\nu(t)=\min(t,M_0-t)\), \(B_0'=\sum_a\nu(g_a)^2\) and \(\Phi(t)=4\int_0^t\nu(u)\,du\). Every intermediate threshold separates the endpoints. Integrating the cut size against \(4\nu\) shows that the sum of the absolute edge differences of \(\Phi\circ g\) is at least \(zM_0^2\).

For edge values \(x\le y\), the increment of \(\Phi\) is at most \(2(y-x)^2\) if either value is an endpoint, by integrating \(4t\) from zero or reflecting. For two interior values add \(2(\nu(x)^2+\nu(y)^2)\) to this bound. On one half this follows by direct integration. Across the midpoint the increment is \(M_0^2-2x^2-2(M_0-y)^2\), and
\(M_0^2\le2(y-x)^2+4(x^2+(M_0-y)^2)\).
Simplicity bounds the interior neighbours of each interior vertex by \(r_0-1\). Each has at least \(z-r_0\) exterior neighbours by the singleton cut, so \(F(g)\ge(z-r_0)B_0'\). Thus
\(zM_0^2\le2F(g)+2r_0 B_0'\le4F(g)\).

For \(Y>0\), choose the sign of \(v\) so \(v_w>0\) and take its positive part \(v^+\). It attains zero by the weighted mean condition and positive degrees. Its squared norm is at most one and \(F(v^+)\le F(v)\). Sort its values with multiplicity in decreasing order from rank zero, padding with zeros. Let \(b_j\) be the value at rank \(j\ell\) and stop at the first zero. Clip to each band \([b_{j+1},b_j]\) and subtract the lower endpoint. Ignore zero widths. Ties at endpoints are excluded from the interior, so each band has at most \(\ell-1<z/2\) interior vertices. The absolute clipped drops on an edge sum to the original absolute drop. Hence
\[
 z\sum_j(b_j-b_{j+1})^2\le4F(v^+),\qquad
 \ell\sum_j b_{j+1}^2\le1 ,
\]
where the second bound uses disjoint groups of \(\ell\) ranks ending at \((j+1)\ell\). Telescoping \(b_0^2\) and applying Cauchy--Schwarz gives
\[
 b_0^4\le\Big(\sum_j(b_j-b_{j+1})^2\Big)
 \Big(2b_0^2+4\sum_j b_{j+1}^2\Big).
\]
Since \(b_0^2\ge Y\) and \(t^2/(2t+4/\ell)\) increases for \(t\ge0\), this proves the bound, which is immediate for \(Y=0\).

\paragraph{The indexed eigenvalue bound.}
The first \(i\) nonprincipal right walk eigenfunctions span an \(i\)-dimensional subspace of the degree-weighted mean-zero vectors. The Euclidean orthogonal projector onto that subspace has trace \(i\), hence some diagonal entry at least \(i/s\). Project that coordinate vector and normalize its Euclidean norm to one to obtain \(v\) with \(Y\ge i/s\). Orthogonality of the eigenfunctions for the degree inner product gives \(F(v)\le (1-x_j)\sum_a a_av_a^2\le d(1-x_j)\). Since \(jc^2\le T\le s/z\) and \(c^2\ge 1/1.01\), we have \(i/s\le1.01/z\). The function \(Y^2/(2Y+8/z)\) increases with \(Y\ge0\), so
\[
 1-x_j\ge\frac{z(i/s)^2}{4d(2i/s+8/z)}
 \ge\frac{z^2i^2}{40.08ds^2}
 \ge\frac{d i^2}{210s^2}.
\]
Here the last comparison follows from \(z=7d/16\).
 
The sum of penalties in \eqref{eq:p} is therefore at most \(2(B-1)_+\) for \(B=\beta\sqrt{210e^4/d}<0.108\beta\), by bounding \(\sum_{j\ge1}[\log(B/j)]_+\) by its first term and the integral from \(1\) to \(B\) if \(B>1\).
In that case
\[
 R\ge(\beta-1)\log2-0.216\beta+2-\log\beta>0.10\beta ,
\]
using \(T\ge\beta\) and \((\log\beta)/\beta\le1/e\).
Otherwise let \(r\) count nonprincipal eigenvalues at most \(-3/4\), \(\Delta\) sum \(1+x_i\) over them, and \(y\) sum the squares of the remaining nonprincipal eigenvalues. Then \(\beta\le1+r+y\), so
\begin{equation}\label{eq:R}
 R\ge r\log2-\log(1+r)+y+0.06L\Delta\ge0.
\end{equation}
The last step uses that \(r\) is an integer.

\section{Identifying a piece of nonpositive gap}
Suppose \(g_X\le0\). We have \(R\ge0\) by the bound for \(B>1\) and by \eqref{eq:R} for \(B\le1\). Thus by \eqref{eq:local}, \(k=0\) is impossible, and so is \(k\ge3\) since \(u-4.5/d>0\). The only possibilities are
\[
 k=1,\quad R\le u+1.5/d\le1.11L/d,\qquad\text{or}\qquad
 k=2,\quad R\le3/d .
\]
They exclude \(B>1\) since then \(\beta>9\).
By \eqref{eq:R}, \(r\le1\) (at \(r=2\) the first two terms give \(\log(4/3)\)), \(\sqrt y<0.0041\), and \(\Delta\le19/d\).
The small eigenvalues now contribute at least \((0.995L-1)y\) to the sum of \(p\). On the exceptional interval \([-1,-1+\Delta]\) we have \(2x+3x^2\ge1-4\Delta>0.999\), so \(p'\ge0.999L-3\).
Subtracting \(\log\beta\le\log(1+r)+y\) gives
\[
 R\ge0.78L(y+\Delta),\qquad
 d(y+\Delta)\le
 \begin{cases}
 1.43 & k=1,\\
 0.28 & k=2 .
 \end{cases}
\]
Simplicity gives \(k\ge s(d+1-s)\) and \(s>z\), hence \(s\ge d+1\). If \(r=0\) then \(dy\ge s-d\ge1\). For \(k=1\) both \(s,d\) must be odd, so \(s-d\ge2\). These contradict the respective bounds.

\subsection{The exceptional eigenvalue}
Now \(r=1\). Write the exceptional eigenvalue as \(-1+\Delta\) and put \(m=s-2d\). By \eqref{eq:tr},
\begin{equation}\label{eq:y}
 y=m/d+2\Delta-\Delta^2+E_0,\qquad 0\le E_0\le(16/7)k/d^2 .
\end{equation}
To exclude \(m<0\), choose a Euclidean unit vector \(v\) with \(A_Xv=(-1+\Delta)Mv\). Cauchy--Schwarz at each vertex gives \(v_i^2\le1/[(1-\Delta)^2(d-2)]<1.25/d\). For the ordinary Laplacian of the complement,
\[
 M+A_X=\ind\ind^\top+\operatorname{diag}(2a_i-s)+L_{\bar X}.
\]
The first and last terms are positive semidefinite. Thus
\(d\Delta\ge\Delta v^\top Mv\ge-m-2k\max_i v_i^2\ge-m-5/d\).
Equation \eqref{eq:y} now gives \(d(y+\Delta)\ge-2m-(15+361)/d>1.9996\), impossible.

For \(m\ge0\), parity and \eqref{eq:y} leave only \((m,k)=(1,1),(0,2)\).
Renormalize \(v\) by \(v^\top Mv=1\). Since
\(\sum_{ij\in E(X)}(v_i+v_j)^2=\Delta\), the ordinary edge energy of \(|v|\) is at most \(\Delta\). Its weighted mean \(\mu=\sum_i a_i|v_i|/V\) satisfies
\[
 \sum_i a_i(|v_i|-\mu)^2\le\Delta/(1-x_2)\le1.01\Delta,\qquad
 \mu^2\ge(1-1.01\Delta)/V>0.499/d^2.
\]
Since \(s\ge d+1\) and \(r=1\), only \(x_s\) is exceptional. Thus \(x_2^2\le y\le1.43/d\), giving \(x_2\le\sqrt{1.43/d}<0.0041\). Also \(s\le2d+1\). Assign zero entries either sign. If \(e_0\) edges have equal signs at their ends, summing
\[
 (|v_i|+|v_j|)^2\ge2\mu^2-2\big((|v_i|-\mu)^2+(|v_j|-\mu)^2\big)
\]
on these edges gives \(3.02\Delta\ge2e_0\mu^2\). When \(m=1\), the larger class contains at least \(d+1\) vertices and sends at most \(d^2\) edges outside. Therefore \(2e_0\ge d-1\) and \(d\Delta>0.16\), contradicting \(1+2.99d\Delta\le1.43\).

\subsection{The last comparison at twice the degree}
When \(m=0\), \(k=2\). If \(X\) is bipartite, its \(d^2-1\) edges and degree cap require at least \(d\) vertices on either shore. Thus \(X=P\) and \(g_X=0\).
Otherwise \(e_0\ge1\), so \(\Delta>0.32/d^2\) and \(y\le2\Delta+4.58/d^2<17\Delta\).

This is where the triangle count is decisive. The small eigenvalues have cubic sum of absolute value at most \(y^{3/2}\). Each normalized triangle has weight at most \((d-2)^{-3}\) per ordering. Consequently
\[
 W_X\ge(1-2/d)^3 U\ge(1-2/d)^3(3-3\Delta-17\cdot0.0041)\Delta>2.8\Delta .
\]
In the exact determinant formula \eqref{eq:det}, the degree term is at most \(-\log(1-2/d)\le2/d+2.01/d^2\), by multiplying the degree ratios \(a_i/d\) and using \(\prod (1-t_i)\ge1-\sum t_i\) for \(t_i\in[0,1]\).
Also \(V\le2d^2\), \(f(-1+\Delta)\le f(-1)=1-\log2\), and the remaining terms contribute at most \(y\). Thus
\[
 C_X\le2L+2/d+2.01/d^2+y
 <2L+2/d+24\Delta <2a+(L-1)W_X .
\]
This contradicts \(g_X\le0\). Finally \eqref{eq:local} gives \(g_X\ge\lambda\beta-2u\), which is at least linear in \(s\) for large \(s\) at fixed \(d\). There are finitely many smaller types. This proves Lemma~\ref{lem:local}. Every term on the right of \eqref{eq:lift} is nonnegative and \(2u>0\). In the one-piece case the regular graph has \(k=0\), so it cannot be \(P\) and its gap is strictly positive. Increasing \(\sigma\) cannot decrease \(Z_\sigma\). The strict bound and the ring examples prove Theorem~\ref{th:sharp}.

\paragraph{The coefficient at large degree.}
No fixed positive amount can be subtracted from \(L-1\) in the triangle penalty while retaining the same base for all large degrees. For \(A=K_{d+1}-e\), \(W_A=1-7/d^2+6/d^3\) and \(\tau(A)=(d-1)(d+1)^{d-2}\). Fix \(\delta>0\) and take \(d\) so large that \(L-1-\delta\ge0\). Using \(\log\tau(A)=(d-1)L-\lambda+(d-2)\log(1+1/d)\), \(W_A\le1\), and \(\log(1+1/d)\le1/d\), we obtain
\[
 \log Z_{L-1-\delta}(A)
 \le \frac{L+\lambda}{d}-\delta .
\]
Since \(\log d=2\log\sqrt d\le2(\sqrt d-1)\) and \(\lambda\le1\), this is negative at every sufficiently large degree. Thus \(Z_{L-1-\delta}(A)<1\). Take a ring of \(h\ge2\) copies of \(A\). Even for two blocks the links use distinct ends. Restoring the deleted edge identifies port-separating forests with trees of \(K_{d+1}\) using that edge, a fraction \(2/(d+1)\) by symmetry. The ratio of these forests to trees of \(A\) is \(2/(d-1)\). The same count as in \eqref{eq:ring} gives the \(h\)th power of the block value times \(h(d+1)/(d-1)\). Let \(h\) tend to infinity at this fixed degree.

\section{A finite list uniform in the penalty}
\subsection{Competitors in every residue}
Take two shores of size \(N\) indexed cyclically and join \(i\) on the left to \(i+j\) on the right for \(0\le j<d\). Cyclic constructions occur in Wallis \cite{Wallis}. The offsets \(1,2\) alone form a spanning cycle, supplying bridgeless bipartite examples at every sufficiently large even order.

For \(N\ge td\) the \(t\) diagonal edges indexed by \(0,d,\ldots,(t-1)d\) are an induced matching. The cyclic spacings are at least \(d\), including the wrap spacing \(N-(t-1)d\ge d\). Thus no selected left vertex is adjacent to a different selected right vertex. Delete these edges and connect every endpoint to a single new vertex. The new degree is \(2t\), the old degrees are restored, and the new neighbors form an independent set. The old cycle persists. For even \(d\), take \(t=d/2\) to realize all large odd orders without triangles or bridges. For odd \(d\), take \(t=(d-1)/2\) to get one deficient vertex. Joining two such graphs, chosen independently, at their deficient vertices gives all sufficiently large even orders with a bridge.

Insert a copy of \(P\) in place of an edge, with a link from each old endpoint to a different port. On an edge in no triangle this preserves \(H\). The number of internal separating forests divided by \(\tau(P)\) is \(\gamma-1\). For the resulting graph \(G'\), a tree using one new link has two choices of link and uses trees of \(G-e\) and \(P\). With both links, exactly one side uses a separating forest and the other a tree. The old separating forests number \(\tau(G)-\tau(G-e)\) by restoring \(e\). Thus
\[
 \tau(G')/\tau(P)=2\tau(G-e)+\tau(G)-\tau(G-e)+(\gamma-1)\tau(G-e)
 =\tau(G)+\gamma\tau(G-e).
\]
Insertion increases \(Z_\sigma\) by \(\gamma Z_\sigma(G-e)\), with zero for a disconnected graph. Repetition along that string has the same increment because deleting a new link leaves the extra block attached only at one port. The opposite colors of the ports preserve bipartiteness in the bipartite construction. Any link in the inserted string is a bridge exactly when the old edge was.

For comparison, the Lean proof obtains its even-order seeds from the bipartite block construction in \cite{A1}, and its other seeds from the circulant constructions verified in the support of \cite{S1}. On an odd cycle of length \(N>3d\), the odd offsets \(1,3,\ldots,d-1\) give a triangle-free connected even-regular graph. For odd degree, use all offsets \(3,5,\ldots,d\) and the matching \((1,2),(3,4),\ldots,(N-2,N-1)\) with labels beginning at zero. The offsets \(3\) and \(5\) connect the graph, because \(2\cdot3-5=1\). The vertex zero then has degree \(d-1\), and every other vertex has degree \(d\). In either construction, the sum of three signed odd offsets is odd and has absolute value smaller than \(N\), so it cannot vanish modulo \(N\); this excludes triangles. Join two odd-degree deficient seeds at their deficient vertices. These constructions give the marked-edge seeds used in the uniform comparison.\par

Start with one fixed triangle-free example per admissible residue and class. Iteration supplies an \(O_d(n)\) upper bound independent of \(\sigma\), and an \(O_d(1)\) bound for unrestricted odd degree by using a bridge. Even regular graphs have no bridge by parity. If deleting a bridge from a bipartite graph gave a component with color classes of sizes \(p,q'\), equality of the two internal degree sums would give \(d(p-q')=\pm1\), impossible.

\subsection{Uniform reduction}
The upper comparison is triangle-free, so its value is independent of \(\sigma\). This lets us bound the core size before choosing the penalty.
For a minimizer in any of these classes let \(B_0\) count the vertices in terminal nonsingletons other than \(P\), and \(P_0\) the singletons. One large piece alone is ruled out by Lemma~\ref{lem:local}. Otherwise \((d-2)P_0\le2q-2+B_0\) by summing degrees minus two. In unrestricted odd degree \eqref{eq:lift} bounds \(B_0,q\), uniformly in \(\sigma\). If bridges are forbidden then \(Q\) is bridgeless, \(q\ge1\), and, writing \(E=|E(Q)|\),
\[
 Z_\sigma(G)\ge(E/q)\exp\big(\epsilon_d B_0+(\eta-2u)(q-1)\big).
\]
Indeed, sum the cut count for \(Q-e\) over all edges, counting each tree \(q\) times. Since \(n\le2dE+B_0\), the exponential is at most \(C_d q(2d+B_0)\). This bounds \(B_0,q,P_0\) in all cases independently of the penalty.

As in \cite[Section~6.3]{Comp}, either all pieces form a ring or one can shorten every nonempty maximal string of copies of \(P\) to one copy. There are at most \(d(B_0+P_0)/2\) such strings. Keeping one copy prevents loops and repeated edges even on a return to a single vertex. Every exterior link of \(P\) lies in no triangle because each port has just one such link and the ports are nonadjacent. Thus shortening and re-expansion preserve the total triangle count and triangle-freeness. They preserve bridgelessness when present, since the internal edges lie on cycles and each alternative route persists. In the bipartite case a whole string imposes the same opposite-color condition on its ends as a single copy.

In the bounded graph \(J\) left by shortening, mark one exterior link per retained string. Its quotient retains the cut bound. In any induced subset of size at least two, a retained \(P\) can be isolated by at most two links. Without a retained block the induced edges are unchanged. Adding \(t_e\) copies at each mark \(e\) gives normalized count
\[
 e^{\sigma W_J} b^{-|V(J)|}
 \sum_{S\subseteq\text{marks}}\gamma^{|S|}\tau(J-S)\prod_{e\in S}t_e.
\]
This follows by successive insertion, which commutes with deletion at untouched marks. For each marked \(J\) and \(n\ge|V(J)|\) in its residue modulo \(2d\), the total \(\sum t_e=(n-|V(J)|)/(2d)\) is a nonnegative integer. Placing it all at a mark of least linear coefficient gives a feasible expansion and attains the constant and linear lower bound, since higher products vanish and all terms are nonnegative. There are finitely many marked graphs. Graphs with no marks have bounded order. Include the ring family separately in residue zero. This proves the finite-list description. At every realized order the factor \(a_i n+c_i\) equals the tree count of a connected expansion divided by \(b^n\), so it is positive even when \(c_i<0\). The ring factor is positive as well.

In the bridgeless class all slopes before multiplication by the exponential are positive. More precisely, after deleting a mark the quotient stays connected and has cycle rank \(q-1\). Deletion preserves the cut bound. Here \(Q\) denotes the quotient of \(J\) including the retained blocks. Deleting a mark leaves the pieces unchanged. We use their old gaps and boundary sizes, so \(\sum_X(k_X-2)=2(q-1)\) still refers to \(Q\). The trees of \(Q-e\) lift with the same internal choices, and their logarithmic contribution is at least \(\eta(q-1)\). Crossing triangles contribute nonnegatively. Hence
\[
 \log Z_\sigma(J-e)\ge \epsilon_d B_0+(\eta-2u)(q-1)>0
\]
for every nonring graph, since \(q=1,B_0=0\) would force \(P_0=0\). Hence at \(\sigma_0\) the slope is strictly greater than \(\gamma/(2d)\) for every nonring graph. Finiteness gives a common starting order for strict comparison at \(\sigma_0\). Each positive row is nondecreasing in \(\sigma\), and the ring has weight zero. This proves the uniform ring assertion.

In unrestricted odd degree, a bounded triangle-free comparison rules out every positive slope at all large orders, uniformly since \(w_i\ge0\). Retain the sublist of zero-slope rows and note that their constant terms are strictly positive by the connected base graph and its positive tree count. The sublist is nonempty in every even residue since actual minima are attained. The same order threshold works for the finite collection of residues. It also excludes bridgeless minimizers by the bridgeless lower bound from the finite list. Finally a positive \(w_i\) multiplies a positive constant or a function with positive slope by \(e^{\sigma w_i}\). Within each case there is a triangle-free upper comparison of the same growth order. Thus a single finite penalty excludes every positive \(w_i\) for all large orders, taking a maximum over finitely many comparisons and residues. Every minimizer must then be triangle-free, because shortening preserves \(H\) and concentration gives a competitor with the same \(H\). Restricting to triangle-free or bipartite graphs removes all exponential factors. Among finitely many affine functions the one with least slope, then least intercept, eventually wins. This proves Theorem~\ref{th:order}.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The sharp additive remainder holds for the displayed coefficient of \(\rho\). These arguments do not determine the full upper boundary at each triangle density, the least penalty producing a triangle-free minimizer, or the first order of eventual behavior. The finite-list description suggests studying how a change in slope competes with one additional triangle.

\paragraph{Research standard, status and verification.}
The author uses his own published research and verification protocol, the AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6 \cite{AIM}. The linked Lean proofs establish the principal claims. They include the normalized matrix-tree identity, local spectral gap, global cut reduction, sharpness, finite catalog and exact attainment, both parity branches and the uniform eventual conclusions. The mathematical statements in the originally private companion \cite{Comp} used here are among the checked dependencies. The guarded source replay built the complete 293-module dependency closure from empty project outputs. A separate clean-base replay compiled the uniform coefficient adapter and checked the detailed declarations. The earlier linked executions, actual source replay and receipt reconciliation are documented in the support. The written competitor constructions and real coarea proof of clipping use alternate routes from the formal proof; the theorem map gives the exact correspondences and assumptions. The exposition follows the organization and readability guide \cite{Guide}. The review and the changes to the written arguments are documented in the support.

\paragraph{AI assistance and actual human assessment.}
The author chose the direction and retains release and correction responsibility. Astra supplied the triangle-sensitive estimate, OpenAI GPT developed the sharp remainder and finite-graph proofs, and OpenAI Codex developed the cutoff and finite-order reduction, integrated and checked the proofs and prepared the exposition. Claude Opus 5.6 (Anthropic) independently reviewed the mathematics and readability of Revision 2 and reported a clean Linux replay. GPT-6.2 (OpenAI) independently reviewed the mathematics, exposition and selected Lean evidence of the preceding Version 1 draft. It did not run Lean. No qualified human mathematical examination has been documented.

\paragraph{Tools and computational resources.}
Python rational arithmetic on a CPU checked scalar margins and finite examples. The formal proof uses Lean 4.19.0 (commit \texttt{6caaee842e94}) with pinned Mathlib. The linked type and transitive axiom reports use only propositional extensionality, classical choice and quotient soundness. The whole source closure and the final adapter match the pinned Windows proof-object hashes. The audit includes exact declaration reports, historical checks and a deliberately false assertion that Lean rejected; the support states the replay prerequisites and limits. The reported Linux replay used pinned prebuilt dependencies and matched the project object hashes. Version 1 uses the same formal sources and audits.

\paragraph{Reproducibility and supporting material.}
The exact Version 1 record is identified by DOI \nolinkurl{10.5281/zenodo.25606356}. Its support ZIP contains the \href{https://doi.org/10.5281/zenodo.25606356}{Lean theorem audit} (\nolinkurl{THEOREM-AUDIT.md}) and the \href{https://doi.org/10.5281/zenodo.25606356}{Lean source replay} (\nolinkurl{README.md}). Open those files at the root of the ZIP. The verification report (\nolinkurl{VERIFICATION-REPORT.md}) gives the dependency pins, checked reports and scope of the companion evidence.

\paragraph{Reuse and declarations.}
The author dedicates the original material to the public domain under CC0 1.0. Third-party materials retain their upstream rights and licenses. The companion retains its original claim status.

\paragraph{Comments and Corrections.}
Comments, questions and suggested corrections are welcome at \url{https://tally.so/r/XxVr7O}. Please identify the edition and statement or page. Released editions will be preserved and substantive corrections linked to the affected edition.


\begingroup\small\begin{thebibliography}{9}\setlength{\itemsep}{2pt}
\bibitem{A1} R. Barritz. \emph{The two lowest spanning-tree counts in regular graphs near multiples of twice the degree}. Version 1, 18 December 2026. \doi{10.5281/zenodo.25335748}.
\bibitem{Alon} N. Alon. The number of spanning trees in regular graphs. \emph{Random Structures \& Algorithms} 1 (1990), 175--181. \doi{10.1002/rsa.3240010204}.
\bibitem{AIM} R. Barritz. \emph{AI Assisted Mathematical Research Public Release Standard}. Version 2.6, \href{https://doi.org/10.5281/zenodo.23575097}{accepted text}, editorial edition 2 (2026). \doi{10.5281/zenodo.23844700}.
\bibitem{Comp} R. Barritz. \emph{Minimum spanning-tree counts in regular graphs of large degree}. Manuscript, revision 1 (originally private), 13 December 2026. In the support under \nolinkurl{companion/Minimum-spanning-tree-counts-r1.pdf}.
\bibitem{Guide} R. Barritz. \emph{Organization and readability of mathematical papers prepared with AI}. Version 1 (2026). \doi{10.5281/zenodo.23844043}.
\bibitem{CGM} G. P. Constantine, V. Ganesh and G. Magda. Measures of information spread, spanning trees, and walks in regular graphs. \emph{Utilitas Mathematica} 127 (2026), 327--339. \doi{10.61091/um127-20}.
\bibitem{Gong} S. Gong, Y. Xu, P. Zou and J. Wang. On bipartite graphs with the minimum number of spanning trees. \emph{Discrete Mathematics} 348 (2025), 114514. \doi{10.1016/j.disc.2025.114514}.
\bibitem{Kos} A. V. Kostochka. The number of spanning trees in graphs with a given degree sequence. \emph{Random Structures \& Algorithms} 6 (1995), 269--274. \doi{10.1002/rsa.3240060214}.
\bibitem{S1} R. Barritz. \emph{Triangle density and spanning trees at finite orders}. Version 1, 23 December 2026. \doi{10.5281/zenodo.25578076}.
\bibitem{SY} J.-S. Sereni and Z. B. Yilma. The number of spanning trees in 4-regular simple graphs. \emph{Electronic Journal of Combinatorics} 31(4) (2024), \#P4.50. \doi{10.37236/12576}.
\bibitem{Wallis} W. D. Wallis. \href{https://combinatorialpress.com/jcmcc-articles/volume-074/triangle-free-graphs/}{Triangle-free graphs}. \emph{Journal of Combinatorial Mathematics and Combinatorial Computing} 74 (2010), 217--221.
\end{thebibliography}\endgroup
\end{document}